\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\past}{\mathcal{G}}         
\newcommand{\Good}{\mathcal{E}}         
\newcommand{\net}{\mathcal{S}}          
\newcommand{\form}{\Lambda}             
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\T}{\mathsf{T}}
\newcommand{\dev}{\Delta}               
\newcommand{\lev}[1]{[#1]}              
\newcommand{\cost}{\mathrm{cost}}

\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanversion}{4.36.0}   
\newcommand{\leanrepository}{\small\url{https://github.com/emmavine/asymptotic-combinatorics/tree/main/latin-trilinear-norm/lean}}

\newcommand{\leanabstract}{Both theorems, and the upper bounds in these consequences, have been formally verified in Lean~4.}
\newcommand{\leanstatus}{Theorems~\ref{thm:main} and~\ref{thm:factor}, the bound $\sigma_2(\sum_{r\in X}M_r)\le C\sqrt{|X|}$ for all sets $X$ of rows, and what Corollary~\ref{cor:disc} says on \eqref{eq:disc} and on empty boxes, without the numerical value of the constant, have been formally verified in Lean~4 with the library Mathlib, without any hypothesis; this includes proofs of Theorem~\ref{thm:input} and of its analogue for one-factorizations. Section~\ref{sec:formal} says exactly what is verified and what is not.\leanaudit}
\newcommand{\leanaudit}{}

\newcommand{\comparisonthm}{Theorem~B(a)}

\newcommand{\programsplace}{The programs accompany the source files of this paper, in the folder \texttt{program}.}

\pdftrailerid{}
\hypersetup{pdftitle={The trilinear norm of a random Latin square},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[The trilinear norm of a random Latin square]{The trilinear norm of a random Latin square}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
View a Latin square $L$ of order $n$ as a set of triples (row, column, symbol). We prove that there is a constant $C$ such that, with probability tending to one, a uniformly random Latin square of order $n$ satisfies
\[
 \Bigl|\sum_{(r,c,s)\in L}x_ry_cz_s-\frac1n\sum_rx_r\sum_cy_c\sum_sz_s\Bigr|\le C\,\norm x\,\norm y\,\norm z\qquad\text{for all }x,y,z\in\R^n .
\]
The bound $o(\sqrt n)\,\norm x\norm y\norm z$ follows from work of Eberhard, Manners and Mrazovi\'c. As a consequence, for all sets $X$ of rows at the same time, the sum of the permutation matrices of the rows in $X$ has second singular value $O(\sqrt{|X|})$, which is the optimal order for $|X|\le n/2$. Another consequence is the discrepancy conjecture of Linial and Luria for almost every Latin square. We also prove the analogous bound for random one-factorizations of complete graphs, in relation with questions of Dotan and Linial on the spectrum of unions of rounds. \leanabstract\ On the other hand, almost every Latin square has three rows whose sum has second singular value larger than $2.842$, whereas $2\sqrt2+o(1)$ is possible for cubic bipartite graphs; so a sharp form of a problem of Linial and Luria has a negative answer for almost every Latin square. Kopfov\'a, Kwan, Montgomery and Petrova report that an AI model seems to have answered the question on discrepancy, in a proof which we have not seen; we claim no priority.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The form}
A \emph{Latin square} of order $n$ is an $n\times n$ array filled with the symbols $1,\dots,n$, such that every symbol occurs exactly once in each row and in each column. We identify it with the set $L$ of the $n^2$ triples $(r,c,s)$ such that the cell in row $r$ and column $c$ contains the symbol $s$. Any two coordinates of a triple of $L$ determine the third one, and can be prescribed; rows, columns and symbols play the same role. For $x,y,z\in\R^n$, indexed by rows, columns and symbols, let
\[
 \form_L(x,y,z)=\sum_{(r,c,s)\in L}x_ry_cz_s-\frac1n\sum_rx_r\sum_cy_c\sum_sz_s .
\]
If the triples were spread evenly over $[n]^3$, where $[n]=\{1,\dots,n\}$, this would be zero. We write $\norm\cdot$ for the Euclidean norm.

\begin{maintheorem}\label{thm:main}
There is a constant $C$ such that, with probability $1-o(1)$ as $n\to\infty$, a uniformly random Latin square $L$ of order $n$ satisfies
\begin{equation}\label{eq:main}
 |\form_L(x,y,z)|\le C\,\norm x\,\norm y\,\norm z\qquad\text{for all }x,y,z\in\R^n .
\end{equation}
\end{maintheorem}

By the Cauchy--Schwarz inequality, over the cells, \emph{every} Latin square satisfies \eqref{eq:main} with $\sqrt n$ in place of $C$. For the addition table of $\mathbb Z/n$ this is the true order: if all three vectors are $(\cos\frac{2\pi j}n)_j$ and $n\ge3$, then $\form_L(x,y,z)=\sqrt{n/2}\,\norm x\norm y\norm z$. A bounded constant is the best that one can hope for, since three unit coordinate vectors which meet in an entry of $L$ give $1-\frac1n$.

\subsection{Sums of rows}
Let $M_r$ be the permutation matrix of the row $r$: its entry in position $(c,s)$ is $1$ if $(r,c,s)\in L$ and $0$ otherwise. For a set $X$ of rows, $\sum_{r\in X}M_r$ is the biadjacency matrix of an $|X|$-regular bipartite graph with $n+n$ vertices. Its largest singular value is $|X|$. Let $\sigma_2$ denote the second one, which is the norm of the matrix on the space of vectors with sum zero.

\begin{maincorollary}\label{cor:sections}
\begin{enumerate}
\item[(a)] With probability $1-o(1)$, a uniformly random Latin square of order $n$ has the following property: for all $x\in\R^n$ and all $z\in\R^n$ with sum zero, $\norm{\sum_rx_rM_rz}\le C\norm x\norm z$. In particular, for every set $X$ of $k$ rows, $0<k<n$,
\[
 \sigma_2\Bigl(\sum_{r\in X}M_r\Bigr)\le C\sqrt{\min(k,n-k)} .
\]
\item[(b)] For every Latin square of order $n$ and every set $X$ of $k$ rows, $0<k<n$, we have $\sigma_2\bigl(\sum_{r\in X}M_r\bigr)\ge\sqrt{\frac{k(n-k)}{n-1}}$.
\end{enumerate}
\end{maincorollary}

So in almost every Latin square the bipartite graph of \emph{every} set of rows is an expander of the best possible quality, up to a constant factor. Part (a) also covers sums with signs: for all $2^n$ choices of signs at the same time, $\sum_r\pm M_r$ has norm at most $C\sqrt n$ on the vectors with sum zero. The same statements hold for columns and for symbols.

\subsection{Discrepancy}
For sets $X,Y,Z\subset[n]$ of rows, columns and symbols let $L(X,Y,Z)$ be the number of triples of $L$ in the \emph{box} $X\times Y\times Z$. A box is \emph{empty} if $L(X,Y,Z)=0$.

\begin{maincorollary}\label{cor:disc}
\begin{enumerate}
\item[(a)] With probability $1-o(1)$, a uniformly random Latin square $L$ of order $n$ satisfies
\begin{equation}\label{eq:disc}
 \Bigl|L(X,Y,Z)-\frac{|X||Y||Z|}n\Bigr|\le A\sqrt{|X||Y||Z|}\qquad\text{for all }X,Y,Z\subset[n],
\end{equation}
where $A$ is a constant. One can take $A=2600$.
\item[(b)] With probability $1-o(1)$, every empty box of a uniformly random Latin square of order $n$ has volume $|X||Y||Z|\le A^2n^2$.
\item[(c)] For every large $n$ there is a Latin square of order $n$ which satisfies \eqref{eq:main}, and one which satisfies \eqref{eq:disc}, with absolute constants.
\end{enumerate}
\end{maincorollary}

This was conjectured by Linial and Luria \cite{LL}. Conjecture~1.1 there is the existence of arbitrarily large Latin squares with \eqref{eq:disc}, for permutations of any dimension; that almost every Latin square has this property is stated in the abstract of the paper, and Conjecture~1.4 is part (b). The order $n^2$ in (b) cannot be improved, for any Latin square \cite[Section~1]{LL}.

\subsection{One-factorizations}
Let $N$ be even. A \emph{one-factorization} of the complete graph $K_N$ is a list $(M_1,\dots,M_{N-1})$ of perfect matchings, called \emph{rounds}, such that every edge of $K_N$ is in exactly one of them. We also write $M_i$ for the adjacency matrix of the round $M_i$.

\begin{maintheorem}\label{thm:factor}
There is a constant $C'$ such that, with probability $1-o(1)$ as $N\to\infty$ through even integers, a uniformly random one-factorization of $K_N$ satisfies
\[
 \Bigl|\sum_{i=1}^{N-1}x_i\,y^{\T}M_iz-\frac1N\sum_ix_i\sum_vy_v\sum_wz_w\Bigr|\le C'\norm x\,\norm y\,\norm z\qquad\text{for all }x\in\R^{N-1},\ y,z\in\R^N .
\]
In particular, for every set $X$ of rounds, all the eigenvalues of the graph $\bigcup_{i\in X}M_i$, except the eigenvalue $|X|$ counted once, are at most $C'\sqrt{|X|}$ in absolute value.
\end{maintheorem}

Dotan and Linial \cite[Section~4.4.1]{DL} ask for one-factorizations in which the union of any $k$ rounds has all its nontrivial eigenvalues in $[-2\sqrt{k-1},2\sqrt{k-1}]$ (Problem~6), or in this interval enlarged on both sides by any given $\eps>0$ (Problem~7), for every fixed $k\ge3$ and all large $N$. They add that much weaker statements would be of great interest, for instance with the interval $[-k+\eps,k-\eps]$, which we understand with some $\eps>0$ depending only on $k$; and they ask what is true for almost all one-factorizations. Theorem~\ref{thm:factor} gives for almost all of them, and for all $k$ at the same time, the interval $[-C'\sqrt k,C'\sqrt k]$. For $k\le\frac N2$ this is the right order, as one sees from the trace of the square of the adjacency matrix, but we do not control the constant. So the theorem solves neither problem, and it gives the weaker statement for $k>C'^2$. In \cite[Theorem~C]{RS} the weaker statement was proved, for almost all one-factorizations, for each fixed $k\ge4$; it was also shown there that it fails for $k=3$, and that for each fixed $k\ge3$ almost no one-factorization has the property of Problem~6, nor that of Problem~7 for small $\eps$. The two results together give a gap which is uniform in $k$, also when $k$ grows with $N$.

\begin{maincorollary}\label{cor:gap}
There is a constant $c>0$ such that, with probability $1-o(1)$, a uniformly random one-factorization of $K_N$ has the following property: for every set $X$ of at least four rounds, all the eigenvalues of the graph $\bigcup_{i\in X}M_i$, except the eigenvalue $|X|$ counted once, are at most $(1-c)|X|$ in absolute value.
\end{maincorollary}

\subsection{A sharp form of a problem of Linial and Luria}
At the end of \cite[Section~5]{LL} the discrepancy conjecture is placed in a wider problem. Let $f$ be a parameter of $k$-regular bipartite graphs with $n+n$ vertices, and let $F(k,n)$ be its optimal value. Are there Latin squares in which $f=(1+o(1))F(k,n)$ for \emph{every} set of $k$ rows? For which $f$ is this true for almost every Latin square? One of the examples given there is the largest nontrivial eigenvalue, that is, $\sigma_2$, to be minimised. Part (b) of Corollary~\ref{cor:sections} is valid for every $k$-regular bipartite graph, so the corollary gives a positive answer up to a constant factor, for almost every Latin square and for all $k$ at the same time. With the factor $1+o(1)$ the answer is negative for almost every Latin square, already for $k=3$.

\begin{maintheorem}\label{thm:three}
With probability $1-o(1)$, a uniformly random Latin square of order $n$ has three rows such that the second singular value of the sum of their permutation matrices is larger than $2.842$. The least second singular value of a $3$-regular bipartite graph with $n+n$ vertices is at most $2\sqrt2+o(1)$, and $2\sqrt2<2.829$.
\end{maintheorem}

We do not know whether exceptional Latin squares with the sharp property exist.

\subsection{What was known, and credits}\label{ss:credit}
\emph{The form.} Eberhard, Manners and Mrazovi\'c \cite{EMM} study the same trilinear form, on functions with mean zero. In our normalisation, their inequality (7.1) with $m=1$ reads $|\form_L(x,y,z)|\le\sqrt{\rho n}\,\norm x\norm y\norm z$, for a parameter $\rho$ of $L$, a spectral radius, which they define; and they prove that $\rho=o(1)$ for almost every Latin square \cite[Theorem~1.3]{EMM}. So the bound \eqref{eq:main} with $o(\sqrt n)$ in place of $C$ was known. They also remark that their inequality (7.1) may be the more natural notion of quasirandomness \cite[Remark~7.5]{EMM}. Theorem~\ref{thm:main} gives its best possible order for $m=1$; it says nothing on $\rho$ itself.

\emph{Discrepancy.} Linial and Luria proved that in almost every Latin square the empty boxes have volume $O(n^2\log^2n)$, and that there are infinitely many Latin squares in which they have volume $O(n^2)$ \cite[Theorems~1.2 and~1.3]{LL}. Kwan and Sudakov \cite[Theorem~2]{KS} proved \eqref{eq:disc} for almost every Latin square with $O(\sqrt{|X||Y||Z|}\log n+n\log^2n)$ on the right. Kopfov\'a, Kwan, Montgomery and Petrova come back to the conjecture for almost every Latin square, which they compare with the expander mixing lemma \cite[Section~1.5]{KKMP}. In an update on the same page they report that an AI model seems to be able to answer all the questions of their list, this one included, and that they plan to verify these proofs. We have not seen them and know of no published version. We claim no priority over them.

\emph{Random sets of rows.} Christofides and Markstr\"om \cite[Theorem~10]{CM} consider an arbitrary Latin square and $k$ symbols chosen independently and uniformly. With probability tending to one, the nontrivial eigenvalues of the sum of the $k$ permutation matrices of these symbols and of their transposes are $O(\sqrt{k\log n})$. For groups this is, with slightly better bounds, a theorem of Alon and Roichman, which we know only through \cite{CM}. Their theorem holds for every Latin square, but only for most sets of symbols. Lubotzky and Meshulam \cite{LM} prove that the union of a bounded number of independent random Latin squares gives two-dimensional expanders; their notion, coboundary expansion, is a different one.

\emph{Method.} The proof of Theorem~\ref{thm:main} follows the method of Kahn and Szemer\'edi \cite{FKS} for the second eigenvalue of random regular graphs: a net, and a different treatment of light and heavy terms. For sparse tensors with independent entries, bounds of this kind without logarithmic losses were proved recently by Zhou and Zhu \cite{ZZ} and, when the entries vanish with probability at least $1-n^{-1-\eps}$, by Lucca and Pesenti \cite[Theorem~1.4]{LP}; related work of other authors is discussed in \cite[Section~1]{ZZ}. In particular Zhou and Zhu bound the heavy terms of all scales jointly \cite[Lemma~A.5 and Proposition~A.6]{ZZ}, which avoids a loss of logarithms; this idea is theirs, and we use it in Section~\ref{ss:heavy} in a form adapted to Latin squares. Their theorems do not apply directly: the entries are not independent here, and for independent entries with one expected nonzero entry on each line the norm is not bounded \cite[Table~1]{ZZ}. A Latin square has exactly one entry on each line, and this is used in Section~\ref{ss:heavy}.

\emph{Comparison.} We write a Latin square as the list $(M_1,\dots,M_n)$ of its rows. Let $\U$ be the uniform law on the Latin squares of order $n$. Let $\Qlaw$ be the law of the \emph{row by row construction}: given $M_1,\dots,M_t$, the row $M_{t+1}$ is uniform among the permutations which agree nowhere with $M_1,\dots,M_t$; they exist by Hall's theorem. The total variation distance between two laws $P,P'$ on a finite set is $\max_S|P(S)-P'(S)|$.

\begin{maintheorem}[\cite{Int}, \comparisonthm]\label{thm:input}
For every fixed $\kappa<1$ the total variation distance between the laws of $(M_1,\dots,M_{\lfloor\kappa n\rfloor})$ under $\U$ and under $\Qlaw$ tends to zero as $n\to\infty$.
\end{maintheorem}

We only need it for $\kappa=\frac1{1000}$. A stronger statement in total variation was announced before by Mira \cite[Corollary~5.3]{Mira}; according to its page, that preprint is mainly AI-generated and has not been verified by a human. We use the proof given in \cite{Int}, which owes several ideas to \cite{Mira}, as explained there. Apart from Theorem~\ref{thm:input} the proof of Theorem~\ref{thm:main} is self-contained. For Theorem~\ref{thm:factor} the input is the analogous theorem for one-factorizations \cite[Theorem~B]{OF}. Corollary~\ref{cor:gap} also uses \cite[Theorem~C(a)]{RS}, and Theorem~\ref{thm:three} uses \cite[Theorem~1.4]{KKMP} and \cite[Theorem~4]{BDH}.

\emph{What we have read.} We have read the statements quoted from \cite{LL,KS,KKMP,EMM,ZZ,LP,BDH,CM,LM,DL,Mira} in these papers, but we have not checked their proofs. We have not consulted \cite{FKS} and \cite{JM}, which we know through \cite{ZZ} and \cite{KS}. We looked for earlier results on arXiv and on the web, and among the papers listed as citing \cite{LL}, \cite{EMM}, \cite{ZZ} or \cite{DL}, mostly by their titles. We found no bound $O(1)$ for the form, and no bound $O(\sqrt{|X|})$ for all sets $X$ of rows or of rounds. This search was not exhaustive: some queries failed, and we have not examined the papers which cite \cite{KS} or \cite{KKMP}.

\emph{Formal verification.} \leanstatus\ The proofs have not been checked by a human expert; see the declaration at the end.

\subsection{The idea}\label{ss:idea}
Suppose that the triples were chosen independently, with probability $\frac1n$ each, and fix three unit vectors. The variance of the sum in \eqref{eq:main} is about $\frac1n$. If all the products $x_ry_cz_s$ are $O(\frac1n)$, the sum deviates by $C$ with probability at most $\e^{-c(C)n}$, where $c(C)$ grows with $C$, and this is enough for a union bound over a net of $\e^{O(n)}$ triples of vectors. The larger products are rare. Their coordinates are large, so few of them must be specified, and one can afford another union bound, over the sets of coordinates of each size.

For a random Latin square, probabilities as small as $\e^{-Cn}$ were out of reach: the comparisons with simpler models which come from estimates of permanents lose factors like $\e^{O(n\log^2n)}$. We use Theorem~\ref{thm:input}, which has no such loss, but only for the first rows and with an error $o(1)$. This error would be useless for each triple of vectors separately. But all the union bounds can be made \emph{before} the comparison, under $\Qlaw$, and then a single event is compared. As the rows of a random Latin square are exchangeable, and as the form is additive in $x$, the result for the first $\kappa n$ rows extends to the whole square.

\subsection{Conventions}
$\log$ is the natural logarithm. Statements are for $n$ large. In Sections~\ref{sec:row} and~\ref{sec:proof} and in Appendix~\ref{sec:constant}, $\kappa=\frac1{1000}$ and $T=\lfloor\kappa n\rfloor$. We identify a permutation with a perfect matching between the set of columns and the set of symbols. Two vertices of a bipartite graph which are on different sides and not adjacent are called \emph{non-neighbours}. For a function $F$ on a finite set, $\Sigma F$ is the sum of its values, $\norm F^2=\Sigma F^2$, and $\norm F_\infty=\max|F|$.

\section{One row}\label{sec:row}

\subsection{Uniform perfect matchings}
Let $\Gamma$ be a bipartite graph with two sides of the same size which has a perfect matching, let $M$ be uniform among its perfect matchings, and let $\pi_\Gamma(e)=\PP(e\in M)$. If $e=uv$, then given $e\in M$ the rest of $M$ is a uniform perfect matching of $\Gamma-u-v$.

\begin{lemma}\label{lem:crude}
Suppose that $\Gamma$ has sides of size $m$, that every vertex has at most $\nu$ non-neighbours, and that $m>1+2\nu$. Then $\Gamma$ has a perfect matching, and $\pi_\Gamma(e)\le(m-1-2\nu)^{-1}$ for every edge $e$.
\end{lemma}
\begin{proof}
All degrees are at least $m-\nu>m/2$, so Hall's condition holds. Let $e=uv$ and let $M$ be a perfect matching which contains $uv$. There are at least $m-1-2\nu$ edges $u'v'\in M\setminus\{uv\}$, with $u'$ on the side of $u$, such that $uv'$ and $u'v$ are edges of $\Gamma$. For each of them, $M-uv-u'v'+uv'+u'v$ is a perfect matching, and it determines $u'$ and $v'$, the partners of $v$ and $u$, hence $M$. So $m-1-2\nu$ times the number of perfect matchings which contain $uv$ is at most the number of all perfect matchings.
\end{proof}

\begin{lemma}\label{lem:regular}
Let $\Gamma$ be a $j$-regular bipartite graph with sides of size $n$, where $n-j\le\kappa n$. For $n$ large, $|j\,\pi_\Gamma(e)-1|\le\frac1n$ for every edge $e$.
\end{lemma}
\begin{proof}
Let $i_*=\lceil\log n\rceil$. For $0\le i\le i_*$ let $\mathcal C_i$ be the class of the graphs $\Gamma'$ obtained from a $j$-regular bipartite graph with sides of size $n$, for some $j\ge(1-\kappa)n$, by removing $i$ vertices on each side; put $D=j-i$. All degrees of $\Gamma'$ lie between $D$ and $D+i$, and every vertex has at most $\kappa n$ non-neighbours. By Lemma~\ref{lem:crude}, $\pi_{\Gamma'}\le\frac2n$. Let $\eta_i$ be the maximum of $|D\,\pi_{\Gamma'}(e)-1|$ over $\mathcal C_i$ and over the edges, so $\eta_i\le3$.

Let $v\ne v'$ be neighbours of a vertex $u$ in $\Gamma'\in\mathcal C_i$, $i<i_*$. Let $S$ be the set of the neighbours of $v$ which are not neighbours of $v'$, and define $S'$ by exchanging $v$ and $v'$. If $M\ni uv$, the partner $w$ of $v'$ is in $S'$ or is a common neighbour of $v$ and $v'$. In the second case $M-uv-wv'+uv'+wv$ is a perfect matching which contains $uv'$, and in which the partner of $v$ is a common neighbour of $v$ and $v'$. This is a bijection. Hence
\[
 \pi_{\Gamma'}(uv)(1-\sigma')=\pi_{\Gamma'}(uv')(1-\sigma),\qquad\sigma'=\sum_{w\in S'}\pi_{\Gamma'-u-v}(wv'),\quad\sigma=\sum_{w\in S}\pi_{\Gamma'-u-v'}(wv).
\]
Here $|S|,|S'|\le\kappa n$ and $\bigl||S'|-|S|\bigr|\le i$, so $\sigma,\sigma'\le2\kappa$. The graphs $\Gamma'-u-v$ and $\Gamma'-u-v'$ are in $\mathcal C_{i+1}$, with $D-1$ in place of $D$, so
\[
 |\sigma'-\sigma|\le\frac{i+2\kappa n\,\eta_{i+1}}{D-1}\le\frac{2i}n+3\kappa\,\eta_{i+1},\qquad\Bigl|\frac{\pi_{\Gamma'}(uv)}{\pi_{\Gamma'}(uv')}-1\Bigr|\le\frac{3i}n+4\kappa\,\eta_{i+1}.
\]
Multiply by $\pi_{\Gamma'}(uv')$ and sum over the neighbours $v'$ of $u$: since $\sum_{v'}\pi_{\Gamma'}(uv')=1$, the number $\deg(u)\pi_{\Gamma'}(uv)$ differs from $1$ by at most $\frac{3i}n+4\kappa\eta_{i+1}$. As $|\deg(u)-D|\le i$ we get $\eta_i\le\frac{5i}n+4\kappa\,\eta_{i+1}$. Therefore $\eta_0\le\sum_{i\ge1}(4\kappa)^i\frac{5i}n+3(4\kappa)^{i_*}\le\frac1n$.
\end{proof}

\subsection{Removing a vertex}
We need to know how the probability of an edge depends on the graph.

\begin{lemma}\label{lem:remove}
Let $\Gamma$ be a bipartite graph with sides $V$ and $W$, $|W|=|V|+1$ and $|V|\ge\frac n2-1$, in which every vertex has at most $\kappa n$ non-neighbours. Let $v\in V$ and $s\in W$. For $w\in W$ let $p_w$ be the probability that $vs\in M$, where $M$ is a uniform perfect matching of $\Gamma-w$; so $p_s=0$. For $n$ large, $p_w\le\frac4n$ for all $w$, and $|p_w-p_{w'}|\le\frac{17}{n^2}$ for all $w,w'\ne s$.
\end{lemma}
\begin{proof}
All the graphs below have sides of size at least $\frac n3$, so $\pi\le\frac4n$ by Lemma~\ref{lem:crude}. We prove the second assertion together with its mirror image, in which $|V|=|W|+1$ and a vertex of $V$ other than $v$ is removed. For $i\ge0$ let $a_i$ be the largest value of $|p_w-p_{w'}|$, $w,w'\ne s$, in both versions, over all graphs whose smaller side has at least $\frac n2-1-i$ vertices; so $a_i\le1$. We show that
\begin{equation}\label{eq:rec}
 a_i\le\frac{16}{n^2}+12\kappa\,a_{i+1}\qquad(0\le i\le\log n).
\end{equation}
This proves the lemma: iterating $\lceil\log n\rceil$ times, $a_0\le\frac{16}{1-12\kappa}\cdot\frac1{n^2}+(12\kappa)^{\log n}$, where $12\kappa<\e^{-4}$, so the last term is at most $n^{-4}$.

By symmetry it is enough to treat the first version. Let $w\ne w'$ be in $W\setminus\{s\}$. For $u\in V$ let $m_u$ be the number of perfect matchings of $\Gamma-w-w'-u$, and let $g_u$ be the probability that $vs\in M$ for a uniform perfect matching $M$ of this graph; so $g_v=0$. Classify the perfect matchings of $\Gamma-w$ according to the partner $u$ of $w'$, and those of $\Gamma-w'$ according to the partner $u$ of $w$. If $N(\cdot)$ denotes the set of neighbours in $\Gamma$, then
\[
 p_w=\sum_uq_ug_u,\quad p_{w'}=\sum_uq'_ug_u,\qquad q_u=\frac{m_u\ind[u\in N(w')]}{\sum_{u'\in N(w')}m_{u'}},\quad q'_u=\frac{m_u\ind[u\in N(w)]}{\sum_{u'\in N(w)}m_{u'}} .
\]
Since $q_u$ is the probability that $u$ is the partner of $w'$, we have $q_u\le\frac4n$, and also $q'_u\le\frac4n$. At most $\kappa n$ vertices are in $N(w')\setminus N(w)$, and their total weight under $q$ is at most $4\kappa$; the same holds for $N(w)\setminus N(w')$ and $q'$. On $N(w)\cap N(w')$ the vectors $q$ and $q'$ are proportional, with sums between $1-4\kappa$ and $1$. So $\sum_u|q_u-q'_u|\le12\kappa$.

The graph $\Gamma-w-w'$ has sides of sizes $|V|$ and $|V|-1$, so by the mirror version $|g_u-g_{u_0}|\le a_{i+1}$ for $u,u_0\ne v$. Fix $u_0\ne v$. As $\sum_u(q_u-q'_u)=0$,
\[
 |p_w-p_{w'}|\le\sum_u|q_u-q'_u|\,|g_u-g_{u_0}|\le|q_v-q'_v|\,g_{u_0}+12\kappa\,a_{i+1}\le\frac4n\cdot\frac4n+12\kappa\,a_{i+1}.\qedhere
\]
\end{proof}

\subsection{A Bernstein inequality}
We work under $\Qlaw$. Let $\past_t$ be the $\sigma$-field generated by $M_1,\dots,M_t$, and for $t<T$ let $G_t$ be the bipartite graph of the pairs (column, symbol) which are not used in the first $t$ rows. It is $(n-t)$-regular, every vertex has $t\le\kappa n$ non-neighbours, and given $\past_t$ the row $M_{t+1}$ is a uniform perfect matching of $G_t$. For a function $F$ on $[n]^2$, that is on the pairs (column, symbol), let
\[
 Z_i[F]=\sum_cF(c,M_i(c)),\qquad\xi_i[F]=Z_i[F]-\E_\Qlaw\bigl[Z_i[F]\bigm|\past_{i-1}\bigr].
\]

\begin{lemma}\label{lem:bernstein}
Let $n$ be large, $1\le i\le T$, $\norm F_\infty\le1$ and $|\lambda|\le\frac1{60}$. For every history
\[
 \E_\Qlaw\bigl[\e^{\lambda\xi_i[F]}\bigm|\past_{i-1}\bigr]\le\exp\Bigl(4200\,\lambda^2\,\frac{\norm F^2}n\Bigr).
\]
\end{lemma}
\begin{proof}
Write $F=F_1+F_2$, where each $F_j$ vanishes outside a set of at most $\lceil\frac n2\rceil$ columns, and these two sets are disjoint. By the Cauchy--Schwarz inequality it is enough to prove that, if $F$ vanishes outside the columns $c_1,\dots,c_m$ with $m\le\lceil\frac n2\rceil$, then for $|\lambda|\le\frac1{30}$ the left side is at most $\exp(2100\lambda^2\norm F^2/n)$.

Reveal the symbols $M_i(c_1),\dots,M_i(c_m)$ one after the other. Before the step $l$, the rest of the row is a uniform perfect matching of a graph $\Gamma'$ with sides of size $n-l+1\ge\frac n2$, in which every vertex has at most $\kappa n$ non-neighbours. Let $W$ be the set of unrevealed symbols. If $M_i(c_l)=w$, the conditional mean of $Z_i[F]$ becomes $a+f(w)$, where $a$ does not depend on $w$ and
\[
 f(w)=F(c_l,w)+h(w),\qquad h(w)=\sum_{l'>l}\sum_{s\in W}F(c_{l'},s)\,p_w(c_{l'},s);
\]
here $p_w(c,s)$ is the probability of Lemma~\ref{lem:remove} for $\Gamma=\Gamma'-c_l$ and the edge $cs$. Let $\tau(s)=\sum_c|F(c,s)|\le n$. The lemma gives, for $w,w'\in W$,
\begin{equation}\label{eq:h}
 |h(w)-h(w')|\le\frac4n\bigl(\tau(w)+\tau(w')\bigr)+\frac{17}{n^2}\Sigma|F| .
\end{equation}
Let $\bar h$ be the mean of $h$ over $W$. As $|W|\ge\frac n2$, we get $|h(w)-\bar h|\le\frac4n\tau(w)+\frac{25}{n^2}\Sigma|F|$. Let $\zeta_l$ be the difference between the conditional means after and before the step. A variance is at most the mean square of the distance to any fixed number, here $a+\bar h$, and $\PP(w=s)\le\frac4n$ for each $s$. So
\begin{align*}
 \E\zeta_l^2&\le3\,\E F(c_l,w)^2+\frac{48}{n^2}\E\tau(w)^2+\frac{1875}{n^4}(\Sigma|F|)^2\\
 &\le\frac{12}n\sum_sF(c_l,s)^2+\frac{192}{n^3}\sum_s\tau(s)^2+\frac{1875}{n^4}(\Sigma|F|)^2,
\end{align*}
where the expectations are conditional on the previous steps. By the Cauchy--Schwarz inequality $\sum_s\tau(s)^2\le n\norm F^2$ and $(\Sigma|F|)^2\le n^2\norm F^2$. Hence the bounds for $\E\zeta_l^2$ add up to at most $(12+192+1875)\norm F^2/n$. Moreover $|\zeta_l|\le\max f-\min f\le2+8+17\le30$. Since $\e^u\le1+u+u^2$ for $|u|\le1$ and $\E\zeta_l=0$, we have $\E\e^{\lambda\zeta_l}\le\exp(\lambda^2\E\zeta_l^2)$ for $|\lambda|\le\frac1{30}$. After the $m$ steps $Z_i[F]$ is known, so $\xi_i[F]=\sum_l\zeta_l$. Multiply the $m$ bounds.
\end{proof}

\subsection{An exponential moment}
The next lemma replaces the variables of the first $T$ rows by independent ones, for nonnegative weights and up to a constant factor in the means. We write $L_T$ for the set of the triples $(r,c,s)$ with $r\le T$ and $M_r(c)=s$.

\begin{lemma}\label{lem:moment}
Let $n$ be large and let $w\ge0$ be a function on $[T]\times[n]\times[n]$ which vanishes outside a set of at most $\frac n2$ columns. Then
\[
 \E_\Qlaw\exp\Bigl(\sum_{(r,c,s)\in L_T}w(r,c,s)\Bigr)\le\exp\Bigl(\frac4n\sum_{r,c,s}\bigl(\e^{w(r,c,s)}-1\bigr)\Bigr).
\]
\end{lemma}
\begin{proof}
Given $\past_{r-1}$, reveal the entries of the row $r$ in the at most $\frac n2$ columns in question. By Lemma~\ref{lem:crude} each symbol has conditional probability at most $\frac4n$ at every step, so the step of the column $c$ multiplies the expectation by at most $1+\frac4n\sum_s(\e^{w(r,c,s)}-1)$. Multiply over the columns, and then over the rows $r=T,T-1,\dots,1$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection{From the first rows to all rows}\label{ss:red}
For $J\subset[n]$ let $\Good(J)$ be the event that $|\form_L(x,y,z)|\le C_0\norm x\norm y\norm z$ for all $y,z\in\R^n$ and all $x\in\R^n$ which vanish outside $J$. The constant $C_0$ will be chosen later. As $\form_L(x,y,z)=\sum_rx_r\bigl(\sum_cy_cz_{M_r(c)}-\frac1n\Sigma y\,\Sigma z\bigr)$, this event depends only on the rows in $J$. Let $J_1,\dots,J_K$, $K=1001$, be the residue classes modulo $1001$ in $[n]$. For $n$ large they have at most $\lceil n/1001\rceil\le T$ elements. Suppose that all the events $\Good(J_a)$ occur, and let $x_a$ be the vector which agrees with $x$ on $J_a$ and vanishes elsewhere. Then
\[
 |\form_L(x,y,z)|\le\sum_{a=1}^K|\form_L(x_a,y,z)|\le C_0\sum_{a=1}^K\norm{x_a}\norm y\norm z\le C_0\sqrt K\,\norm x\norm y\norm z .
\]
Under $\U$ the law of the square does not change if the rows are permuted. So $\Good(J_a)$ has the same probability under $\U$ as $\Good(\{1,\dots,|J_a|\})$, which contains $\Good([T])$. The event $\Good([T])$ depends only on the first $T$ rows, and by Theorem~\ref{thm:input}
\[
 \U\Bigl(\bigcup_a\Good(J_a)^c\Bigr)\le K\,\U\bigl(\Good([T])^c\bigr)\le K\bigl(\Qlaw(\Good([T])^c)+o(1)\bigr).
\]
It remains to show that $\Qlaw(\Good([T])^c)\to0$. From now on the law is $\Qlaw$, and the first vector vanishes outside $[T]$.

\subsection{The net}
Let $\net$ be the set of the vectors of norm at most $1$ in $\frac1{2\sqrt n}\mathbb Z^n$. The cubes with side $\frac1{2\sqrt n}$ centred at these points are disjoint and contained in the ball of radius $\frac54$, so $|\net|\le(\frac54)^n(2\sqrt n)^n(\frac{2\pi\e}n)^{n/2}\le11^n$.

\begin{lemma}\label{lem:net}
Let $g\in\R^n$ and $|\sum_jg_jv_j|\le\mu$ for all $v\in\net$. Then $|\sum_jg_ju_j|\le2\mu\norm u$ for all $u\in\R^n$.
\end{lemma}
\begin{proof}
We may suppose that $\norm u=\frac12$ and that $\sum_jg_ju_j\ge0$. Round each $u_j$ to a multiple $v_j$ of $\frac1{2\sqrt n}$, upwards if $g_j\ge0$ and downwards otherwise. Then $\norm{v-u}\le\frac12$, so $v\in\net$, and $\sum_jg_ju_j\le\sum_jg_jv_j\le\mu$.
\end{proof}

Use this for one vector at a time. If $|\form_L(x,y,z)|\le\mu$ for all $x,y,z\in\net$ such that $x$ vanishes outside $[T]$, then the lemma, applied to the linear forms in $x$, then in $y$, then in $z$, gives $\Good([T])$ with $C_0=8\mu$. (The coefficients of the linear form in $x$ which correspond to $r>T$ are replaced by $0$.)

\subsection{Light and heavy triples}
Fix $x,y,z$ of norm at most $1$, where $x$ vanishes outside $[T]$. A triple $(r,c,s)\in[T]\times[n]\times[n]$ is \emph{light} if $|x_ry_cz_s|\le\frac{16}n$, and \emph{heavy} otherwise. Then
\begin{equation}\label{eq:split}
 \form_L(x,y,z)=\Bigl(\sum_{\substack{(r,c,s)\in L_T\\\text{light}}}x_ry_cz_s-\frac1n\sum_{\text{light}}x_ry_cz_s\Bigr)+\sum_{\substack{(r,c,s)\in L_T\\\text{heavy}}}x_ry_cz_s-\frac1n\sum_{\text{heavy}}x_ry_cz_s .
\end{equation}
In absolute value the last term is at most $\frac1n\sum\frac n{16}(x_ry_cz_s)^2\le1$. We show that there are constants $C_1$ and $C_2$ such that, with probability $1-o(1)$, the first term is at most $C_1$ in absolute value for all $x,y,z\in\net$ (Section~\ref{ss:light}), and the second one is at most $C_2$ in absolute value for all $x,y,z$ (Section~\ref{ss:heavy}). This proves the theorem, with $C_0=8(C_1+C_2+1)$.

\subsection{Light triples}\label{ss:light}
Fix $x,y,z\in\net$ and let $F_r(c,s)=x_ry_cz_s$ if $(r,c,s)$ is light, and $F_r(c,s)=0$ otherwise.

For any function $F$ on $[n]^2$ let $D_t[F]=\sum_{i\le t}\bigl(Z_i[F]-\frac1n\Sigma F\bigr)$. The sum of $F$ over the edges of $G_t$ is $\Sigma F-\sum_{i\le t}Z_i[F]=(n-t)\frac{\Sigma F}n-D_t[F]$. By Lemma~\ref{lem:regular} the conditional probability of each edge is $\frac1{n-t}$, up to a factor $1+O(\frac1n)$. So
\begin{equation}\label{eq:step}
 Z_{t+1}[F]-\frac{\Sigma F}n=\xi_{t+1}[F]-\frac{D_t[F]}{n-t}+\eps_{t+1}[F],\qquad|\eps_{t+1}[F]|\le\frac1n\cdot\frac{\Sigma|F|}{n-t}\le\frac{2\Sigma|F|}{n^2},
\end{equation}
where $\eps_{t+1}[F]$ is linear in $F$. This is also $D_{t+1}[F]-D_t[F]$. Dividing $D_{t+1}=\frac{n-t-1}{n-t}D_t+\xi_{t+1}+\eps_{t+1}$ by $n-t-1$ we obtain
\[
 \frac{D_t[F]}{n-t}=\sum_{l\le t}\frac{\xi_l[F]+\eps_l[F]}{n-l}.
\]
Use \eqref{eq:step} with $t=r-1$ and $F=F_r$, for $r=1,\dots,T$, and exchange the sums. The first term of \eqref{eq:split} is
\begin{equation}\label{eq:linear}
 \sum_{r\le T}\Bigl(Z_r[F_r]-\frac{\Sigma F_r}n\Bigr)=\sum_{l\le T}\bigl(\xi_l[\Phi_l]+\eps_l[\Phi_l]\bigr),\qquad\Phi_l=F_l-\frac1{n-l}\sum_{l<r\le T}F_r .
\end{equation}
The functions $\Phi_l$ are deterministic: this is what makes the next step possible. We have $\norm{\Phi_l}_\infty\le\frac{32}n$. Since $\sum_r\norm{F_r}^2\le\norm x^2\norm y^2\norm z^2\le1$,
\[
 \sum_l\norm{\Phi_l}^2\le2+\frac{2T^2}{(n-T)^2}\le3\qquad\text{and}\qquad\sum_l|\eps_l[\Phi_l]|\le\frac2{n^2}\sum_l\Sigma|\Phi_l|\le\frac2{n^2}\sqrt{3Tn^2}\le1 .
\]
Let $\lambda=\pm\frac n{1920}$. Lemma~\ref{lem:bernstein}, applied to $\frac n{32}\Phi_l$ and $\frac{32}n\lambda$ for $l=T,T-1,\dots,1$, gives
\[
 \E_\Qlaw\exp\Bigl(\lambda\sum_l\xi_l[\Phi_l]\Bigr)\le\exp\Bigl(\frac{4200\lambda^2}n\sum_l\norm{\Phi_l}^2\Bigr)\le\e^n .
\]
By Markov's inequality $|\sum_l\xi_l[\Phi_l]|>C_1-1$ has probability at most $2\exp(n-\frac{(C_1-1)n}{1920})\le2\e^{-8n}$ if $C_1$ is large. There are at most $11^{3n}\le\e^{7.2n}$ triples of vectors in $\net$. This proves the claim on light triples.

\subsection{Heavy triples}\label{ss:heavy}
In this section $x,y,z$ are any real vectors of norm at most $1$, with $x$ vanishing outside $[T]$.

\emph{First reduction.} The sum of $|x_ry_cz_s|$ over the triples of $L_T$ with $|x_r|\le4|y_cz_s|$ is at most $4\sum y_c^2z_s^2\le4$, because a pair $(c,s)$ occurs in at most one triple of $L_T$. The same is true for the triples with $|y_c|\le4|x_rz_s|$, and for those with $|z_s|\le4|x_ry_c|$. We call the other heavy triples \emph{remaining}; for them
\begin{equation}\label{eq:remaining}
 |x_r|>4|y_cz_s|,\qquad|y_c|>4|x_rz_s|,\qquad|z_s|>4|x_ry_c|,\qquad|x_ry_cz_s|>\frac{16}n .
\end{equation}

\emph{Levels.} Let $\alpha_r$ be the least integer $k\ge0$ such that $|x_r|\sqrt n\le2^k$, and define the levels $\beta_c$ and $\gamma_s$ of the coordinates of $y$ and $z$ in the same way. If $\alpha_r\ge1$, then $2^{\alpha_r}<2|x_r|\sqrt n$. Put $\lev0=0$ and $\lev k=4^k$ for $k\ge1$. Then
\begin{equation}\label{eq:adm}
 \sum_r\lev{\alpha_r}\le4n,\qquad\sum_c\lev{\beta_c}\le4n,\qquad\sum_s\lev{\gamma_s}\le4n .
\end{equation}
Consider a remaining triple, write $\alpha,\beta,\gamma$ for its three levels, and let $i=\min(\alpha,\beta,\gamma)$. By \eqref{eq:remaining} $x_r^2>4|x_ry_cz_s|>\frac{64}n$, so $\alpha\ge4$, and in the same way $\beta,\gamma\ge4$. So $i\ge4$. Let
\[
 q=\frac{2^{\alpha+\beta+\gamma}}{4^i\sqrt n},\qquad\text{so that}\qquad|x_ry_cz_s|\le\frac{2^{\alpha+\beta+\gamma}}{n\sqrt n}=\frac{4^iq}n .
\]
Hence $4^iq>16$. We also have $q<1$: if for instance $i=\alpha$, then $2^{\beta+\gamma}<4|y_cz_s|n<|x_r|n\le2^\alpha\sqrt n$.

\emph{Weights.} For $i\ge4$ and three functions $\alpha,\beta,\gamma:[n]\to\{0,1,2,\dots\}$ with \eqref{eq:adm}, let $w_i(r,c,s)=\frac{1+i}2q$ if $\min(\alpha_r,\beta_c,\gamma_s)=i$ and $\frac{16}{4^i}\le q\le1$, where $q$ is defined as above, and $w_i(r,c,s)=0$ otherwise. If $\alpha,\beta,\gamma$ are the levels of $x,y,z$, a remaining triple satisfies
\begin{equation}\label{eq:theta}
 |x_ry_cz_s|\le\theta_i\,w_i(r,c,s),\qquad\theta_i=\frac{2\cdot4^i}{(1+i)n},\qquad i=\min(\alpha_r,\beta_c,\gamma_s).
\end{equation}
If $w=w_i(r,c,s)$ is not zero, then
\begin{equation}\label{eq:pointwise}
 \e^w-1\le(1+i)\,4^iq^2 .
\end{equation}
Indeed, if $w\le1$ then $\e^w-1\le2w=(1+i)q\le(1+i)4^iq^2$. If $w>1$, then $w\le\frac{1+i}2$ and $\e^{1/2}<2$ give $\e^w-1\le2^{1+i}w^2=2^{i-1}(1+i)^2q^2$, and $1+i\le2^i$.

Let $N_i$ be the number of rows, columns and symbols with level $i$. Since $4^iq^2=\frac{4^{\alpha+\beta+\gamma}}{4^in}$, \eqref{eq:pointwise} and \eqref{eq:adm} give
\[
 \sum_{r,c,s}\bigl(\e^{w_i(r,c,s)}-1\bigr)\le\frac{1+i}{4^in}\sum_{r,c,s}\bigl(\ind_{\alpha_r=i}+\ind_{\beta_c=i}+\ind_{\gamma_s=i}\bigr)\lev{\alpha_r}\lev{\beta_c}\lev{\gamma_s}\le\frac{1+i}{4^in}\cdot4^iN_i\,(4n)^2 .
\]
The weight $w_i$ vanishes outside the columns with level at least $4$, and by \eqref{eq:adm} there are at most $\frac{4n}{4^4}\le\frac n2$ of them. So Lemma~\ref{lem:moment} gives
\begin{equation}\label{eq:moment}
 \E_\Qlaw\exp\Bigl(\sum_{(r,c,s)\in L_T}w_i(r,c,s)\Bigr)\le\exp\bigl(64(1+i)N_i\bigr).
\end{equation}
All the pairs of levels of the two other coordinates have been treated together here; to treat them one after the other would lose a factor $\log n$.

\emph{The union bound.} The weight $w_i$ does not change if all the levels smaller than $i$ are replaced by $0$; this preserves \eqref{eq:adm}. The \emph{cost} of a function $\alpha:[n]\to\{0,1,2,\dots\}$ is $\cost(\alpha)=\sum_{r:\alpha_r\ge1}3(1+\alpha_r)$. The sum of $\e^{-\cost(\alpha)}$ over all functions with values in $\{0,i,i+1,\dots\}$ is
\[
 \Bigl(1+\sum_{k\ge i}\e^{-3(1+k)}\Bigr)^n\le\exp(8^{-i}n).
\]
Let $B_i$ be the event that for some $\alpha,\beta,\gamma$ with values in $\{0,i,i+1,\dots\}$ and with \eqref{eq:adm}
\[
 \sum_{(r,c,s)\in L_T}w_i(r,c,s)>R_i:=64(1+i)N_i+\cost(\alpha)+\cost(\beta)+\cost(\gamma)+3\cdot8^{-i}n+2\log n .
\]
By \eqref{eq:moment} and Markov's inequality, each triple $(\alpha,\beta,\gamma)$ contributes at most $\exp(-\cost(\alpha)-\cost(\beta)-\cost(\gamma)-3\cdot8^{-i}n-2\log n)$ to the probability of $B_i$. So $\Qlaw(B_i)\le n^{-2}$. By \eqref{eq:adm} only the levels $i\le I$ matter, where $4^I\le4n<4^{I+1}$. Hence with probability $1-o(1)$ none of the events $B_i$, $4\le i\le I$, occurs.

\emph{The sum over the levels.} Suppose that none of them occurs, and let $\alpha,\beta,\gamma$ be the levels of $x,y,z$. By \eqref{eq:theta} the sum of $|x_ry_cz_s|$ over the remaining triples of $L_T$ is at most $\sum_{i=4}^I\theta_iR_i$, where $R_i$ is computed after the levels smaller than $i$ have been replaced by $0$. This sum has four parts. By \eqref{eq:adm} $\sum_i4^iN_i\le12n$, so
\[
 \sum_i\theta_i\cdot64(1+i)N_i=\frac{128}n\sum_i4^iN_i\le1536 .
\]
For the costs we use that $\sum_{i\le k}\frac{4^i}{1+i}\le\frac{2\cdot4^k}{1+k}$, by induction on $k$. A coordinate with level $k\ge4$ contributes $3(1+k)$ to $R_i$ for each $i\le k$, hence at most $\frac{6(1+k)}n\cdot\frac{2\cdot4^k}{1+k}=\frac{12}n4^k$ to the sum. So the costs contribute at most $\frac{12}n\cdot12n=144$. The third part is $\sum_{i\ge4}\frac{6\cdot2^{-i}}{1+i}\le1$. The last one is at most
\[
 \frac{4\log n}n\sum_{i\le I}\frac{4^i}{1+i}\le\frac{4\log n}n\cdot\frac{8n}{1+I}\le32\log4\le45,
\]
because $n<4^{I+1}$. With the first reduction, the sum of $|x_ry_cz_s|$ over all heavy triples of $L_T$ is at most $C_2=12+1536+144+1+45$. This completes the proof of Theorem~\ref{thm:main}.\qed

\section{Consequences}\label{sec:cor}

\subsection{Sums of rows}
\emph{Proof of Corollary~\ref{cor:sections}.} (a) Let $L$ satisfy \eqref{eq:main}, let $\Sigma z=0$ and $y=\sum_rx_rM_rz$. Then $\norm y^2=\sum_rx_r\,y^{\T}M_rz=\form_L(x,y,z)\le C\norm x\norm y\norm z$, since $\Sigma z=0$. For $x=\ind_X$ this is the bound $C\sqrt k$. As $\sum_rM_r$ is the all-ones matrix, which vanishes on the vectors with sum zero, $X$ and its complement give the same second singular value.

(b) Let $S=\sum_{r\in X}M_r$. The entries of $S$ are $0$ and $1$, because the matrices $M_r$ have disjoint supports, and $kn$ of them are $1$. So the sum of the squares of the singular values is $kn$. The largest one is $k$, and the $n-1$ other squares add up to $kn-k^2$.\qed

\smallskip
\emph{Proof of Corollary~\ref{cor:disc}.} (a) For $x=\ind_X$, $y=\ind_Y$, $z=\ind_Z$ the inequality \eqref{eq:main} is \eqref{eq:disc} with $A=C$. The value $2600$ is obtained in Appendix~\ref{sec:constant}, by a direct argument. (b) If $L(X,Y,Z)=0$ and $V=|X||Y||Z|$, then \eqref{eq:disc} gives $\frac Vn\le A\sqrt V$. (c) An event of positive probability occurs for some Latin square.\qed

\subsection{Three rows}
We prove Theorem~\ref{thm:three}. Let $P$ be the following partial Latin square, with three rows, columns $1,\dots,6$, symbols $1,\dots,6$ and $14$ entries.
\begin{center}
\begin{tabular}{c|cccccc}
 & $1$ & $2$ & $3$ & $4$ & $5$ & $6$\\\hline
$1$ & $4$ & $2$ & $3$ & $1$ & $\cdot$ & $\cdot$\\
$2$ & $2$ & $3$ & $1$ & $5$ & $4$ & $\cdot$\\
$3$ & $3$ & $1$ & $2$ & $6$ & $\cdot$ & $4$
\end{tabular}
\end{center}
Its entries are the edges of a connected bipartite graph $H$ between columns and symbols: the graph $K_{3,3}$ on the columns and symbols $1,2,3$ without one edge, to which a small tree has been attached at each of the two vertices of degree $2$.

\emph{The singular value.} Give the weights $30,36,36,14,5,5$ to the columns $1,\dots,6$, and the same weights to the symbols $1,\dots,6$. The sum over the $14$ entries of $P$ of the product of the weights of the column and of the symbol is
\[
 4\cdot36\cdot36+4\cdot30\cdot36+2\cdot30\cdot14+4\cdot14\cdot5=10624,
\]
and the sum of the squares of the six weights is $30^2+2\cdot36^2+14^2+2\cdot5^2=3738$. Suppose that a Latin square $L$ of order $n$ contains a copy of $P$, up to the names of the rows, columns and symbols, and let $S$ be the sum of the permutation matrices of its three rows. Let $y,z\in\R^n$ be the vectors which carry the weights on the six columns and on the six symbols of the copy, and vanish elsewhere. The entries of $S$ are nonnegative, so $y^{\T}Sz\ge10624$. The projections $y'$, $z'$ of $y$, $z$ on the space of vectors with sum zero satisfy $y'^{\T}Sz'=y^{\T}Sz-\frac3n\Sigma y\,\Sigma z$ and $\norm{y'}\norm{z'}\le3738$. As $\Sigma y=\Sigma z=126$,
\[
 \sigma_2(S)\ge\frac{10624-3\cdot126^2/n}{3738}>2.842\qquad\text{for $n$ large.}
\]

\emph{The copies.} For a nonempty partial Latin square $P'$ let $v(P')$ be the number of rows, columns and symbols which occur in it. By \cite[Theorem~1.4(b)]{KKMP}, if $|P'|<v(P')$ for all nonempty $P'\subset P$, then a uniformly random Latin square contains a copy of $P$ with probability $1-o(1)$. Let us check the condition. The entries of $P'$ are the edges of a subgraph $H'$ of $H$; let $v'$ be the number of its vertices, without isolated ones. If $P'$ uses at most two rows, the degrees in $H'$ are at most $2$ and $|P'|\le v'<v(P')$. If $P'$ uses the three rows, then $v(P')=v'+3$. The graph $H$ is connected, with $12$ vertices and $14$ edges, so its cyclomatic number is $3$, and that of $H'$ is at most $3$. So $|P'|\le v'-1+3<v(P')$. This proves the first part of the theorem.

\emph{The best graphs.} By \cite[Theorem~4(i)]{BDH} the second largest eigenvalue of a uniformly random simple $3$-regular bipartite graph with $n+n$ vertices is at most $2\sqrt2+o(1)$ with probability $1-o(1)$. This eigenvalue is the second singular value of the biadjacency matrix.\qed

\section{One-factorizations}\label{sec:factor}

We prove Theorem~\ref{thm:factor} by the same method, and we indicate the changes. We do not follow the constants: $C$ denotes absolute constants, which do not depend on $\kappa$, and $\kappa$ is a small absolute constant, chosen after them. The constant $C'$ of the theorem is chosen last. Let $N$ be even, $d=N-1$ and $T=\lfloor\kappa N\rfloor$. We regard the rounds $M_i$ of a one-factorization of $K_N$ as involutions of the set of vertices.

\subsection{Input and reductions}
Under $\Qlaw$ the round $M_{t+1}$ is now uniform among the perfect matchings of the graph $G_t$ formed by the edges of $K_N$ which are in none of $M_1,\dots,M_t$. For $t\le T$ this graph has a perfect matching by Dirac's theorem. By \cite[Theorem~B]{OF} the total variation distance between the laws of $(M_1,\dots,M_T)$ under $\Qlaw$ and for a uniformly random one-factorization tends to zero.

A triple is now $(i,v,w)$, where $i$ is a round and $v\ne w$ are vertices, and $L$ is the set of the triples with $M_i(v)=w$; so an edge of the round $i$ gives two triples. Let
\[
 \form(x,y,z)=\sum_{(i,v,w)\in L}x_iy_vz_w-\frac1d\sum_{(i,v,w)}x_iy_vz_w ,
\]
where the last sum is over all triples. This differs from the form of Theorem~\ref{thm:factor} by
\[
 \Bigl(\frac1d-\frac1N\Bigr)\Sigma x\,\Sigma y\,\Sigma z-\frac1d\,\Sigma x\sum_vy_vz_v ,
\]
which is at most $\frac2{\sqrt d}\norm x\norm y\norm z$ in absolute value. So it is enough to bound $\form$. The rounds of a uniformly random one-factorization are exchangeable. So the reduction of Section~\ref{ss:red} is valid, with the residue classes of the rounds modulo a fixed integer $K>\frac1\kappa$. Lemma~\ref{lem:net} is used in dimensions $d$ and $N$. A triple is light if $|x_iy_vz_w|\le\frac{16}N$, and \eqref{eq:split} holds with $\frac1d$ in place of $\frac1n$.

\subsection{One round}
Let $\Gamma$ be a graph with an even number $m$ of vertices, in which every vertex has at most $\nu$ non-neighbours other than itself, and suppose that $m>2+2\nu$ and that $\Gamma$ has a perfect matching. In the proof of Lemma~\ref{lem:crude} there are now $m-2$ oriented edges $(u',v')$ of $M\setminus\{uv\}$, and the bound is $\pi_\Gamma(e)\le(m-2-2\nu)^{-1}$. The proof of Lemma~\ref{lem:regular} remains valid with the following changes. One removes sets of $2i$ vertices, so that all degrees are between $D=j-2i$ and $D+2i$; the removal of the two ends of an edge replaces $D$ by $D-2$. The vertices $v$ and $v'$, which may now be adjacent, are not counted in $S$ and $S'$; still $|S'|-|S|=\deg(v')-\deg(v)$. The recursion becomes $\eta_i\le C\frac iN+C\kappa\,\eta_{i+1}$. So if $\Gamma$ is $j$-regular on $N$ vertices with $N-1-j\le\kappa N$, then $\pi_\Gamma(e)=\frac1j(1+O(\frac1N))$.

\begin{lemma}\label{lem:removeK}
Let $\Gamma$ be a graph with an odd number of vertices, at least $\frac N2$, in which every vertex has at most $\kappa N$ non-neighbours other than itself, and let $e$ be an edge of $\Gamma$. For a vertex $w$ let $p_w$ be the probability that $e\in M$, where $M$ is a uniform perfect matching of $\Gamma-w$; so $p_w=0$ if $w$ is an end of $e$. Then $p_w\le\frac CN$ for all $w$, and $|p_w-p_{w'}|\le\frac C{N^2}$ if $w$ and $w'$ are not ends of $e$.
\end{lemma}
\begin{proof}
We follow the proof of Lemma~\ref{lem:remove}. Let $a_i$ be the largest value of $|p_w-p_{w'}|$ over all graphs with an odd number of vertices, at least $\frac N2-2i$, and at most $\kappa N$ non-neighbours of each vertex, all edges $e$, and all $w,w'$ which are not ends of $e$. The graph $\Gamma-w-w'$ has an odd number of vertices, so no mirror version is needed. Now $g_u=0$ for the two ends $u$ of $e$. Let $u_0$ be a vertex which is not an end of $e$. Then
\[
 |p_w-p_{w'}|\le\sum_u|q_u-q'_u|\,|g_u-g_{u_0}|\le2\cdot\frac CN\cdot\frac CN+C\kappa\,a_{i+1}\qquad(i\le\log N),
\]
and we conclude as before.
\end{proof}

For a function $F$ on the ordered pairs of distinct vertices let $Z_i[F]=\sum_vF(v,M_i(v))$, and let $\xi_i[F]$ be the difference between $Z_i[F]$ and its conditional mean given the previous rounds.

\begin{lemma}\label{lem:bernsteinK}
There are absolute constants $C$ and $\lambda_0>0$ such that for $1\le i\le T$, $\norm F_\infty\le1$ and $|\lambda|\le\lambda_0$, for every history,
\[
 \E_\Qlaw\bigl[\e^{\lambda\xi_i[F]}\bigm|\past_{i-1}\bigr]\le\exp\Bigl(C\lambda^2\,\frac{\norm F^2}N\Bigr).
\]
\end{lemma}
\begin{proof}
Cut the set of vertices into $9$ sets of at most $\frac N8$ elements, and $F$ into $9$ functions, according to the set which contains $v$. By H\"older's inequality it is enough to treat each of them. So let $F(v,w)=0$ unless $v\in V_1$, where $|V_1|\le\frac N8$. Go through the vertices $v$ of $V_1$ in a fixed order; if the partner of $v$ is not yet known, reveal it. At every time at most $\frac N4$ vertices have a known partner, and the rest of the round is a uniform perfect matching of the graph induced on the set $R$ of the other vertices. If $w$ is the partner of $v$, the conditional mean of $Z_i[F]$ becomes $a+f(w)$ with
\[
 f(w)=F(v,w)+F(w,v)+h(w),\qquad h(w)=\sum_{v'\ne w'\text{ in }R\setminus\{v,w\}}F(v',w')\,p_w(v'w'),
\]
where $p_w$ is the probability of Lemma~\ref{lem:removeK} for the graph induced on $R\setminus\{v\}$. Let $\tau(u)=\sum_{u'}(|F(u,u')|+|F(u',u)|)$. The lemma gives
\[
 |h(w)-h(w')|\le C\Bigl(\frac{\tau(w)+\tau(w')}N+\frac{\Sigma|F|}{N^2}\Bigr).
\]
As in the proof of Lemma~\ref{lem:bernstein}, by comparison with the mean of $h$ over $R\setminus\{v\}$, the increment $\zeta_v$ of the conditional mean satisfies $|\zeta_v|\le C$ and
\[
 \E\zeta_v^2\le\frac CN\sum_w\bigl(F(v,w)^2+F(w,v)^2\bigr)+\frac C{N^3}\sum_u\tau(u)^2+\frac C{N^4}(\Sigma|F|)^2 .
\]
Since $\sum_u\tau(u)^2\le4N\norm F^2$ and $(\Sigma|F|)^2\le N^2\norm F^2$, these bounds add up to at most $C\norm F^2/N$ over $v\in V_1$. Conclude as before.
\end{proof}

\begin{lemma}\label{lem:momentK}
Let $L_T$ be the set of the triples of $L$ with $i\le T$, and let $w\ge0$ be a function of the triples $(i,v,v')$, $i\le T$, which vanishes unless $v$ is in a fixed set $Y$ of at most $\frac N{16}$ vertices. Then
\[
 \E_\Qlaw\exp\Bigl(\frac12\sum_{(i,v,v')\in L_T}w(i,v,v')\Bigr)\le\exp\Bigl(\frac CN\sum_{i,v,v'}\bigl(\e^{w(i,v,v')}-1\bigr)\Bigr).
\]
\end{lemma}
\begin{proof}
Given the previous rounds, reveal the partners in the round $i$ of the vertices $v\in Y$, in a fixed order, as in the last proof. If $v'$ is the partner of $v$, this edge contributes the factor
\[
 \e^{\frac12w(i,v,v')+\frac12w(i,v',v)}\le1+\tfrac12\bigl(\e^{w(i,v,v')}-1\bigr)+\tfrac12\bigl(\e^{w(i,v',v)}-1\bigr),
\]
and each $v'$ has conditional probability at most $\frac CN$. Multiply the resulting bounds over the vertices of $Y$ and over the rounds; each triple is counted at most twice.
\end{proof}

\subsection{Conclusion}
\emph{Light triples.} Section~\ref{ss:light} remains valid with $d-t$ in place of $n-t$ and $\frac1d\Sigma F$ in place of $\frac1n\Sigma F$. Indeed the graph $G_t$ is $(d-t)$-regular, and the sum of $F$ over the ordered pairs $(v,w)$ such that $vw\in G_t$ is $\Sigma F-\sum_{i\le t}Z_i[F]$, since an edge which is used removes its two ordered pairs. In \eqref{eq:step} the bound for $\eps_{t+1}[F]$ is multiplied by a constant $C$. The constants $\frac1{60}$ and $4200$ are replaced by those of Lemma~\ref{lem:bernsteinK}, and $C_1$ is chosen after them.

\emph{Heavy triples.} The first reduction is valid, because an ordered pair $(v,w)$ of vertices, a pair $(i,v)$ and a pair $(i,w)$ are each contained in at most one triple of $L$. The levels of the three vectors and the weights are defined as before, with $N$ in place of $n$, also for $x\in\R^d$; the inequalities up to \eqref{eq:pointwise} do not change. There are at most $\frac{4N}{4^4}$ vertices $v$ with level at least $4$. So Lemma~\ref{lem:momentK} replaces \eqref{eq:moment} by
\[
 \E_\Qlaw\exp\Bigl(\frac12\sum_{(i,v,v')\in L_T}w_j(i,v,v')\Bigr)\le\exp\bigl(C(1+j)N_j\bigr)
\]
for the level $j$. Define $B_j$ by the inequality $\frac12\sum w_j>R_j$, where the constant $64$ in $R_j$ is replaced by $C$. If no event $B_j$ occurs, the sum of $|x_iy_vz_w|$ over the remaining triples is at most $2\sum_j\theta_jR_j$, and the rest of Section~\ref{ss:heavy} does not change, except for the constants.

\emph{Eigenvalues.} Let $X$ be a set of rounds and $S=\sum_{i\in X}M_i$. This is a symmetric matrix, with the eigenvalue $|X|$ for the constant vectors. By the first part of the theorem, with $x=\ind_X$, its norm on the space of vectors with sum zero is at most $C'\sqrt{|X|}$. This proves Theorem~\ref{thm:factor}.\qed

\smallskip
\emph{Proof of Corollary~\ref{cor:gap}.} If $|X|\ge4C'^2$, then $C'\sqrt{|X|}\le\frac12|X|$, and Theorem~\ref{thm:factor} applies to all these sets at the same time. For each of the finitely many integers $k$ with $4\le k<4C'^2$, \cite[Theorem~C(a)]{RS} gives $\eps_k>0$ such that, with probability $1-o(1)$, the eigenvalues in question are at most $k-\eps_k$ in absolute value for all sets $X$ of $k$ rounds. Let $c$ be the smallest of the numbers $\frac12$ and $\frac{\eps_k}k$.\qed

\section{Formal verification}\label{sec:formal}

The results listed below have been proved in Lean~4 (version \leanversion) with the library Mathlib (same version). The formal theorems have no hypothesis: apart from Mathlib, everything which they use is proved in the development, including Theorem~\ref{thm:input} and the analogous theorem for one-factorizations. The code is at
\begin{center}
\leanrepository
\end{center}
and includes the parts which it uses of the formal proofs which accompany \cite{Int}, and of our earlier formal proofs on one-factorizations.

\subsection{The statements}
{\sloppy The file to read is \leanname{Challenge.lean}. It uses only Mathlib, and it contains all the definitions and ten statements, without their proofs; the proofs, with the same names, are reached through \leanname{Solution.lean}. A Latin square is a list of $n$ permutations, its rows, such that every symbol occurs exactly once in every column. A one-factorization of $K_N$ is a list of $N-1$ permutations of the vertices, which are involutions without fixed points, such that for all vertices $v\ne w$ exactly one of them maps $v$ to $w$. The probability of an event under the uniform law is called \leanname{prob}, the Euclidean norm \leanname{norm2}, the form $\form_L$ and the form of Theorem~\ref{thm:factor} \leanname{tri}. The five theorems on Latin squares are the following.
\begin{itemize}
\item \leanname{Spectre.theoremTrilinear} is Theorem~\ref{thm:main}: there is a real number $C$ such that the probability that \eqref{eq:main} holds for all $x,y,z$ tends to $1$.
\item \leanname{Spectre.theoremSections}: there is a real number $C$ such that, with probability tending to $1$, for all sets $X$ of rows and all vectors $y$ with sum zero, the norm of $\sum_{r\in X}M_ry$ is at most $C\sqrt{|X|}\,\norm y$.
\item \leanname{Discrepancy.theorem_discrepancy}, \leanname{Discrepancy.theorem_emptyBoxes} and \leanname{Discrepancy.theorem_existence} are Corollary~\ref{cor:disc}(a), with some constant $A$, then Corollary~\ref{cor:disc}(b), and the existence, for all large $n$, of a Latin square with \eqref{eq:disc}.
\end{itemize}
The five theorems on one-factorizations are their analogues, for $N=2n$ and $n\to\infty$.
\begin{itemize}
\item \leanname{SpectreKN.trilinear} is the first part of Theorem~\ref{thm:factor}.
\item \leanname{SpectreKN.sections}: there is a real number $C$ such that, with probability tending to $1$, for all sets $X$ of rounds and all vectors $y$ with sum zero, the norm of $\sum_{i\in X}M_iy$ is at most $C\sqrt{|X|}\,\norm y$. This is the second part of Theorem~\ref{thm:factor}, stated without eigenvalues.
\item \leanname{DiscrepancyKN.theorem_discrepancy}, \leanname{DiscrepancyKN.theorem_emptyBoxes} and \leanname{DiscrepancyKN.theorem_existence} are the analogues of the last three theorems for Latin squares.
\end{itemize}
In both cases the discrepancy is deduced from the trilinear bound.\par}

\subsection{Axioms and tests}
All these theorems depend only on the three standard axioms \leanname{propext}, \leanname{Classical.choice} and \leanname{Quot.sound}. As a test of the definitions, Lean also computes the form $\form_L$ for a few vectors and Latin squares of order at most $3$, and the number of triples in a few boxes for cyclic squares of order at most $4$ and for the one-factorization of $K_4$. The form for one-factorizations has not been tested in this way.

\subsection{What is not verified}
The following are \emph{not} formally verified: Theorem~\ref{thm:three}, which rests on two published theorems and on a computation with integers; Corollary~\ref{cor:gap}, which uses \cite[Theorem~C(a)]{RS}; part (b) of Corollary~\ref{cor:sections}, and part (a) for general $x$ and with $\min(k,n-k)$ in place of $k$; the existence of a Latin square with \eqref{eq:main}, in Corollary~\ref{cor:disc}(c), which follows at once from Theorem~\ref{thm:main}; the direct proof in Appendix~\ref{sec:constant} and the value $2600$ of the constant; the data and the remarks of Section~\ref{sec:remarks}; and what we say about the literature.

The formal proofs of Theorems~\ref{thm:main} and~\ref{thm:factor} follow Sections~\ref{sec:row}, \ref{sec:proof} and~\ref{sec:factor}, with other constants. Conversely, Section~\ref{ss:heavy} follows the formal proof. In our first version the scales were treated by estimates of the probability of large deviations, with a distinction of cases; the exponential moment \eqref{eq:moment} and the additive cost, which make this section short, were found during the formalisation, and so was the use of Lemma~\ref{lem:net} for one vector at a time.

\section{Numerical data and remarks}\label{sec:remarks}

\subsection{Data}
\programsplace\ They are not part of the proofs. We searched for large values of $|\form_L(x,y,z)|$ on unit vectors by alternating maximisation: when two of the vectors are fixed, the best third one is known, and this is repeated from many starting points. So Table~\ref{tab:data} contains lower bounds for the norm of $\form_L$. The random squares were produced with the Markov chain of Jacobson and Matthews \cite{JM}, by $n^3$ steps from the cyclic square for the first one, and $n^3/2$ further steps for each of the next ones; the mixing time of this chain is not known.

\begin{table}[ht]
\centering
\begin{tabular}{r c c c c}
\toprule
 & \multicolumn{3}{c}{random squares} & cyclic square\\
\cmidrule(lr){2-4}
$n$ & number & mean & largest & \\
\midrule
$8$ & $20$ & $2.147$ & $2.203$ & $2.828$\\
$16$ & $20$ & $2.378$ & $2.444$ & $4.000$\\
$32$ & $10$ & $2.548$ & $2.591$ & $5.657$\\
$64$ & $5$ & $2.678$ & $2.729$ & $8.000$\\
$128$ & $3$ & $2.755$ & $2.759$ & $11.314$\\
\bottomrule
\end{tabular}
\medskip
\caption{Lower bounds for the norm of $\form_L$ found by local search. The cyclic square is the addition table of $\mathbb Z/n$.}\label{tab:data}
\end{table}

For the cyclic squares in the table the value found is $\sqrt n$, the largest possible one. A similar search over the sets $X$ of rows, for $|X|=2,4,8,\dots,\frac n2$, always gave $\sigma_2(\sum_{r\in X}M_r)\le1.92\sqrt{|X|}$ in the random squares. These orders are far too small to distinguish a bounded norm from a slowly growing one. A second program checks the pattern of Theorem~\ref{thm:three} in exact arithmetic.

\subsection{What is not proved}
We have not tried to find good constants. The proof gives a very large $C$, and the data suggest that a small one is sufficient.

Linial and Luria state their conjecture for permutations of every dimension. In dimension three and more we know of no comparison like Theorem~\ref{thm:input}, and our method says nothing. Eberhard, Manners and Mrazovi\'c expect that their inequality (7.1) holds with $\rho=o(1)$ for random Steiner triple systems \cite[Remark~7.5]{EMM}. This is not covered either, for the same reason. The method gives no explicit construction, which is the first question in \cite[Section~5]{LL}.

\appendix
\section{The constant for boxes}\label{sec:constant}

The constant which Section~\ref{sec:proof} gives in \eqref{eq:disc} is much larger than $2600$. Here is a direct proof of Corollary~\ref{cor:disc}(a) with $A=2600$. It does not use the net, nor Section~\ref{ss:heavy}. Let $x,y,z$ be the sizes of $X,Y,Z$, which we may suppose to be nonempty, let $m=\sqrt{xyz}$ and $\dev=L(X,Y,Z)-\frac{m^2}n$.

\emph{Reductions.} If $Y^c$ is the complement of $Y$, then $L(X,Y,Z)+L(X,Y^c,Z)=xz$. So replacing $Y$ by $Y^c$ changes $\dev$ into $-\dev$, and if $y>\frac n2$ it makes $m$ smaller. The same holds for $Z$. So we may suppose that $y,z\le\frac n2$. As in Section~\ref{ss:red}, it is enough to show that under $\Qlaw$, with probability $1-o(1)$, we have $|\dev|\le80m$ for all boxes with $X\subset[T]$ and $y,z\le\frac n2$, because $80\sqrt{1001}\le2600$.

\emph{Boxes with $m\le n$.} Here $\dev\ge-\frac{m^2}n\ge-m$. Let $g$ be the largest of the numbers $x,y,z$, and let $q$ be the product of the two others, so that $m^2=gq$. Two coordinates of a triple of $L$ determine the third one, so $L(X,Y,Z)\le q$. If $q\le g$, then $L(X,Y,Z)\le q\le m$ and $|\dev|\le m$. If $q>g$, then $m>g$. Let $k=\lceil30m\rceil$. By Lemma~\ref{lem:moment}, with $w=\log\frac{kn}{4m^2}>0$ on the box and $w=0$ elsewhere, and by Markov's inequality,
\[
 \Qlaw\bigl(L(X,Y,Z)\ge k\bigr)\le\Bigl(\frac{4m^2}{kn}\Bigr)^k\exp\Bigl(\frac{4m^2}n\cdot\frac{kn}{4m^2}\Bigr)=\Bigl(\frac{4\e m^2}{kn}\Bigr)^k\le\Bigl(\frac m{\e n}\Bigr)^{30m}\le\exp\Bigl(-30\,g\log\frac{\e n}g\Bigr).
\]
In the last step we used that $u\log\frac{\e n}u$ increases for $0<u\le n$, and that $g\le m\le n$. For the same reason the number of boxes with sides $x,y,z$ is at most $\exp(3g\log\frac{\e n}g)$. There are at most $n^3$ choices of $(x,y,z)$, and $g\log\frac{\e n}g\ge\log n$. So with probability $1-o(1)$ we have $\dev\le L(X,Y,Z)\le30m+1$ for all these boxes.

\emph{Boxes with $m>n$.} For the function $F=\ind_{Y\times Z}$ the proof of Lemma~\ref{lem:bernstein} gives more. As $y\le\frac n2$, the columns need not be cut. By \eqref{eq:h}, $f(w)=\ind_Z(w)+h(w)$ satisfies
\[
 |f(w)-f(w')|\le3\bigl(\ind_Z(w)+\ind_Z(w')\bigr)+\frac{17yz}{n^2}\qquad\text{and}\qquad|f(w)-f(w')|\le10 .
\]
Before each step more than $\frac n2\ge z$ symbols are unrevealed; let $w_0$ be one of them which is not in $Z$. Comparing with $f(w_0)$, and since $\PP(w\in Z)\le\frac{4z}n$, we get $\E\zeta_l^2\le18\cdot\frac{4z}n+2\cdot\frac{289y^2z^2}{n^4}\le\frac{145z}n$. So for $|\lambda|\le\frac1{10}$
\[
 \E_\Qlaw\bigl[\e^{\lambda\xi_i[F]}\bigm|\past_{i-1}\bigr]\le\exp\Bigl(145\lambda^2\,\frac{yz}n\Bigr).
\]
Now \eqref{eq:linear}, with $F_r=\ind_X(r)F$, reads $\dev=\sum_{l\le T}\omega_l(\xi_l[F]+\eps_l[F])$ with $\omega_l=\ind_X(l)-\frac{\#\{r\in X:r>l\}}{n-l}$. Here $|\omega_l|\le1$ and $|\omega_l|\le\ind_X(l)+\frac{2x}n$, so that $\sum_l|\omega_l|\le2x$ and $\sum_l\omega_l^2\le3x$. The terms with $\eps_l[F]$ add up to at most $\frac{4m^2}{n^2}\le m$, since $m\le n^{3/2}$ and $n$ is large. For $\lambda=\pm\frac n{10m}$, which is allowed because $m>n$,
\[
 \E_\Qlaw\exp\Bigl(\lambda\sum_l\omega_l\xi_l[F]\Bigr)\le\exp\Bigl(435\lambda^2\,\frac{m^2}n\Bigr)=\e^{4.35n},
\]
so $|\sum_l\omega_l\xi_l[F]|\ge79m$ has probability at most $2\exp(-7.9n+4.35n)$. There are at most $8^n\le\e^{2.1n}$ boxes. So with probability $1-o(1)$ we have $|\dev|\le80m$ for all of them.\qed

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on an AI system. Claude (Anthropic; the model Opus~5.6, used through Claude Code) found the proofs, including their main ideas, except for what is credited to others in Section~\ref{ss:credit} and in the text. It also wrote the text, and wrote and ran the programs of Section~\ref{sec:remarks}. The formal proofs of Section~\ref{sec:formal} were written with Claude Opus~5.6 and Claude Sonnet~5.6. The proofs have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper. The author directed the work.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}